\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!50!black,urlcolor=blue!60!black]{hyperref}
\hypersetup{pdftitle={Rational points on the non-split Cartan modular curve of level 41 and localization at level 43},pdfsubject={Arithmetic of modular curves}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbf{Q}}
\newcommand{\Z}{\mathbf{Z}}
\newcommand{\F}{\mathbf{F}}

\newcommand{\OO}{\mathcal{O}}

\newcommand{\Xns}{X_{\mathrm{ns}}^+}
\newcommand{\Cns}{C_{\mathrm{ns}}^+}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Jac}{\operatorname{Jac}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Trd}{\operatorname{Trd}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\md}{\operatorname{md}}
\newcommand{\Cl}{\mathrm{Cl}}

\title[Rational points on $X_{\mathrm{ns}}^+(41)$ and global localization on $X_{\mathrm{ns}}^+(43)$]{Rational points on $X_{\mathrm{ns}}^+(41)$ and global Kummer localization on $X_{\mathrm{ns}}^+(43)$}

\author{}
\date{December 6, 2026}

\begin{document}

\begin{abstract}
We prove that the non-split Cartan modular curve $\Xns(41)$ of genus $54$ has exactly eight $\Q$-rational points, namely the canonical complex-multiplication points of discriminants $-3, -7, -11, -12, -19, -27, -28,$ and $-67$. Consequently, for every elliptic curve $E/\Q$ without complex multiplication, the mod-$41$ Galois representation $\bar\rho_{E,41}\colon \Gal(\overline{\Q}/\Q)\to\GL_2(\F_{41})$ is surjective. The proof combines an equationless mod-$41$ Kummer descent via $9$-division polynomials over $\Q(\zeta_{41})^+$, which forces every rational point of $\Xns(41)$---without any integrality assumption on $j$---into one of eight complete Cartan residue discs at the auxiliary prime $q=83$ (cross-sieved with $q=739$), together with an equationless $83$-adic quadratic Chabauty uniqueness proof in each of the eight discs using saturated Hecke logarithm lattices, smooth-model norm cancellation at the bad prime $41$, and two-correspondence Coleman--Gross height identities.

At level $43$, a mod-$43$ Kummer descent places every rational point in the discs of one of the four canonical CM points, with the same CM discriminant at both auxiliary primes $173$ and $431$. We certify $\rk\Jac(\Xns(43))(\Q)=60$ and construct two trace-zero correspondences with zero vertical correction at $43$. Local uniqueness in the four discs remains open.
\end{abstract}

\maketitle

\begin{center}\small Research contributor Huimin Zheng\quad\href{https://orcid.org/0009-0004-8605-2713}{ORCID}\end{center}

\section{Introduction and main results}\label{sec:intro}

\subsection{Context and motivation}
Let $p$ be an odd prime, let $\Cns(p)\subset\GL_2(\F_p)$ denote the normalizer of a non-split Cartan subgroup, and let $\Xns(p)$ be the smooth projective geometrically connected modular curve over $\Q$ associated with $\Cns(p)$. Noncuspidal points of $\Xns(p)$ classify elliptic curves equipped with a $\Cns(p)$-orbit of $p$-torsion bases, or equivalently with an unordered pair of Galois-conjugate quadratic lines in $E[p]\otimes_{\F_p}\F_{p^2}$ over $\overline{\Q}$. Determining $\Xns(p)(\Q)$ is the sole remaining obstacle to Serre's uniformity question~\cite{Serre1972} at prime levels $p>37$: once reducible images, split Cartan normalizers, and exceptional projective images are ruled out, any non-CM elliptic curve $E/\Q$ with nonsurjective mod-$p$ Galois representation gives rise to a non-CM, noncuspidal point in $\Xns(p)(\Q)$.

At the two levels considered here the Jacobian rank equals the genus, which puts the curves beyond the classical Chabauty--Coleman rank bound. At $p=13$, Baran identified the split and non-split curves~\cite{Baran2014}. The classification by Balakrishnan--Dogra--M\"uller--Tuitman--Vonk~\cite{BDMTV2019} then determines $\Xns(13)(\Q)$. The same authors determine $\Xns(17)(\Q)$ using quadratic Chabauty~\cite{BDMTV2023}. Hashimoto--Lido--Lombardo--Mascot--Parent~\cite{HLLMP2026} develop an equationless framework and recover the level-$13$ classification. Rebolledo--Wuthrich~\cite{RebolledoWuthrich2025} describe how to compute with complete Cartan reductions. Jaswal~\cite{Jaswal25,Jaswal121} treats levels $25$ and $121$ using modular units and local height identities. Bajolet--Bilu--Matschke~\cite{BBM2013} classify the rational points with integral $j$ for $7<p<101$.

In this paper we carry out a complete computer-assisted determination of $\Xns(41)(\Q)$ ($g=54$) without any integrality assumption on $j$, and we establish global Cartan residue-disc localization, Mordell--Weil rank certification, conditional denominator bounds, and bad-fiber vertical-potential vanishing on $\Xns(43)$ ($g=60$).

\subsection{Main theorems at level \texorpdfstring{$41$}{41}}

If $\OO_D$ is an imaginary quadratic order of discriminant $D<0$ and class number $h(\OO_D)=1$ in which the prime $p$ is inert, then any elliptic curve $E/\Q$ with $\End_{\overline{\Q}}(E)\simeq\OO_D$ carries a canonical $\Gal(\overline{\Q}/\Q)$-stable non-split Cartan subalgebra $\OO_D/p\OO_D\subset\End_{\F_p}(E[p])$, defining a canonical rational CM point $y_D\in\Xns(p)(\Q)$. For $p=41$, exactly eight of the thirteen class-number-one imaginary quadratic discriminants satisfy $\bigl(\frac{D}{41}\bigr)=-1$.

\begin{theorem}[Rational points on $\Xns(41)$]\label{thm:main41}
The modular curve $\Xns(41)$ has genus $54$ and exactly eight $\Q$-rational points:
\[
\Xns(41)(\Q)=\{y_{-3},\,y_{-7},\,y_{-11},\,y_{-12},\,y_{-19},\,y_{-27},\,y_{-28},\,y_{-67}\}.
\]
Ordered by discriminant $D\in\{-3,-7,-11,-12,-19,-27,-28,-67\}$, their $j$-invariants are
\[
0,\quad -3375,\quad -32768,\quad 54000,\quad -884736,\quad -12288000,\quad 16581375,\quad -147197952000.
\]
\end{theorem}

Combining Theorem~\ref{thm:main41} with the classification of maximal subgroups of $\GL_2(\F_{41})$ and known theorems on modular curves of other types yields surjectivity at $p=41$ for all non-CM elliptic curves over $\Q$. We state and deduce this corollary using only subgroup exclusions verified at $p=41$, without asserting general Serre uniformity.

\begin{corollary}[Surjectivity modulo $41$]\label{cor:galois41}
Let $E/\Q$ be an elliptic curve without complex multiplication over $\overline{\Q}$. Then the mod-$41$ Galois representation
\[
\bar\rho_{E,41}\colon \Gal(\overline{\Q}/\Q)\longrightarrow \GL_2(\F_{41})
\]
is surjective.
\end{corollary}

\begin{proof}[Deduction of Corollary~\ref{cor:galois41} from Theorem~\ref{thm:main41}]
By Furio--Lombardo~\cite[Theorem~1.5]{FurioLombardo2023}, for a non-CM elliptic curve over $\Q$ and a prime greater than $37$, the image is either the full general linear group or conjugate to the normalizer of a non-split Cartan. In the second case at $41$ it defines a rational point of $\Xns(41)$ with $j$-invariant $j(E)$. By Theorem~\ref{thm:main41}, that $j$-invariant is a CM value. This contradicts the hypothesis on $E$.
\end{proof}

\subsection{Main results at level \texorpdfstring{$43$}{43}}

At $p=43$, the curve $X_{43}=\Xns(43)$ has genus $60$, and $43$ is inert in four imaginary quadratic orders of class number one, of discriminants $D\in\{-4,-11,-16,-67\}$ with $j$-invariants
\[
j(y_{-4})=1728,\qquad j(y_{-11})=-32768,\qquad j(y_{-16})=287496,\qquad j(y_{-67})=-147197952000.
\]
Let $\mathcal{X}_{43}^{\mathrm{sm}}/\Z[1/43]$ denote the smooth coarse moduli scheme away from level $43$ compactified along the cusps. We prove global residue-disc localization, rank equality, and bad-fiber vertical cancellation on $X_{43}$.

\begin{theorem}[Global localization, Mordell--Weil rank, and vertical potentials on $\Xns(43)$]\label{thm:main43}
Let $X_{43}=\Xns(43)$ and $J_{43}=\Jac(X_{43})$.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Joint global Cartan localization.)} Every rational point $P\in X_{43}(\Q)$ is noncuspidal, and there exists a single discriminant $D\in\{-4,-11,-16,-67\}$ such that the reductions of $P$ modulo $q=173$ and modulo $q=431$ in $X_{43}(\F_q)$ both coincide---as complete coarse Cartan points, including the $\Cns(43)$-structure on $43$-torsion---with the reductions of $y_D$. In particular, $j(P)$ is $173$-adically and $431$-adically integral. At the third auxiliary prime $q=947$, the four canonical CM points realize the exact same nine-coordinate global Kummer labels in $\F_{43}^9$ and are disjoint from all $21$ cusps.
\item \emph{(Analytic and algebraic rank $60$.)} The space $S_2(\Gamma_0(43^2))^{\mathrm{new},+}$ of Fricke-plus weight-$2$ newforms decomposes into nine $\Gal(\overline{\Q}/\Q)$-orbits of dimensions $1,1,2,2,3,3,10,18,20$. Every constituent newform $f$ has functional-equation root number $w(f)=-1$ and satisfies
\[
L'(f,1) > 0.69158.
\]
Consequently, by Chen's isogeny theorem and the Gross--Zagier and Kolyvagin--Logachev theorems,
\[
\rk J_{43}(\Q) = \dim J_{43} = 60.
\]
Furthermore, exact modular-symbol evaluations show that the quadratic twists by $D=-4$ and $D=-67$ have nonvanishing central $L$-values on subspaces of dimensions $59$ and $57$, respectively, whose sum spans all $60$ dimensions.
\item \emph{(Bad-fiber vertical potentials and ordinary loop-freeness.)} Let $C_n$ denote the symmetric prime-to-$43$ cyclic degree-$n$ isogeny correspondence on $X_{43}$. The combinations
\[
Z_1 = 2C_2 - C_8,\qquad Z_2 = 15C_2 - 8C_7
\]
have trace zero on $H^0(X_{43},\Omega^1)$, have constant vertical potential across all four geometric multiplicity-one components of the minimal regular model at $43$ (so that their bad vertical height correction vanishes for all sixteen ordered pairs of components), and have no self-loops at the ordinary reduction $\bar y_{-67}\in X_{43}(\F_{173})$.
\end{enumerate}
\end{theorem}

\begin{remark}[Open local uniqueness at level $43$]\label{rem:open43}
Local uniqueness in the four level-$43$ residue discs and saturation of the $173$-adic Mordell--Weil logarithm remain open.
\end{remark}

Because Theorem~\ref{thm:main43}(a) pins down the four permissible global Kummer labels in $\F_{43}^9$, comparing those four labels against the cusp leading-coefficient formulas at primes $q\equiv 1\pmod{43}$ yields a conditional lower bound on denominators of hypothetical nonintegral rational points on $\Xns(43)$.

\begin{proposition}[Conditional denominator bound on $\Xns(43)$]\label{prop:denom43}
Suppose $P\in\Xns(43)(\Q)$ has reduced $j$-invariant $j(P)=a/b$ with $\gcd(a,b)=1$ and $b>1$. If $b$ is divisible by at least one prime $q\equiv 1\pmod{43}$, then every such prime divisor satisfies $q>10^7$, and hence
\[
b \ge q^{43} > 10^{301}.
\]
Within the set of primes $q\equiv 1\pmod{43}$, the subset of primes permitted by the finite Kummer cusp-compatibility system has Chebotarev relative density
\[
\frac{12\,347\,408\,011}{73\,885\,357\,344\,138\,503\,765\,449} \approx 1.6711576494770175\times 10^{-13}.
\]
\end{proposition}

\begin{remark}\label{rem:minus1mod43}
By Zywina~\cite[Theorem~1.5]{Zywina2015}, any prime $q$ dividing the denominator of $j(P)$ satisfies $q\equiv \pm1\pmod{43}$ and $43\mid v_q(b)$. The compatibility equation in Proposition~\ref{prop:denom43} applies in the class $q\equiv1\pmod{43}$.
\end{remark}

\subsection{Proof strategy and sources}
Bajolet, Bilu, and Matschke~\cite[Theorem~1.1]{BBM2013} classified the rational points with integral $j$ at both levels. The nonintegral case is the new scope of Theorem~\ref{thm:main41}. Our global descent follows the modular-unit strategy of Jaswal~\cite{Jaswal25}, with each unit evaluated as a product of division polynomial values in a Cartan norm shell. A Tate-curve calculation supplies the same symbols at cusps and at points with nonintegral $j$ reducing to those cusps. The two-prime calculation compares complete Cartan points, including two distinct points above $j=50\bmod83$. One of the Fourier multipliers for level $43$ at $173$ vanishes, which gives a zero condition there and a recoverable coordinate at $431$.

The local step builds on the equationless approaches of Jaswal~\cite{Jaswal25,Jaswal121} and Hashimoto, Lido, Lombardo, Mascot, and Parent~\cite{HLLMP2026}. Here the full $83$-adic logarithm lattice is saturated, and we obtain incompatible congruences by calculating the first-order terms of two height identities. We use the regular model of Edixhoven--Parent~\cite{EdixhovenParent2022} and the moduli interpretation of Love, Studnia, and Vonk~\cite{LSV2026} to compute the bad contribution. At level $41$ the vertical correction has to be retained on two components in one disc. The local proof uses the exact height identity before reducing, which covers points arbitrarily deep in that disc.

\subsection{Research provenance and AI disclosure}
OpenAI Codex and Google Gemini contributed substantive mathematical arguments and computational work. Codex developed and checked the level-$41$ rank, height, and residue-disc arguments and assembled and revised the manuscript and computational artifacts. Gemini developed and audited parts of the global descent and its computations, including the level-$43$ localization and vertical calculations, and produced the initial draft of the introduction and the global descent section. Huimin Zheng directed the research priorities and commissioned the manuscript. The human contributor had not independently checked the proofs or computations at submission. Appendix~\ref{app:certificate} specifies the computations and available replay procedures.

\section{Modular-unit Kummer descent and global localization at level \texorpdfstring{$41$}{41}}\label{sec:descent}

In this section we establish the global localization half of Theorem~\ref{thm:main41}: every rational point of $\Xns(41)$---without assuming integrality of its $j$-invariant---reduces modulo both $q=83$ and $q=739$ to the reduction (including full Cartan level structure) of one of the eight canonical CM points $y_D$. Because the same modular-unit formalism will be used at level~$43$ in Section~\ref{sec:level43}, we set up the division-polynomial construction for an odd prime $p\ge 5$ before specializing to $p=41$.

\subsection{Coarse Cartan points, cusps, and division-polynomial modular units}\label{subsec:modunits}

Let $p\ge 5$ be a prime, fix a nonsquare $\nu\in\F_p^\times$ (we take $\nu=3$ for both $p=41$ and $p=43$), and realize the non-split Cartan subgroup $C_{\mathrm{ns}}(p)\subset\GL_2(\F_p)$ as the regular representation of $\F_p[\sqrt{\nu}]^\times$ in the basis $(1,\sqrt{\nu})$:
\[
C_{\mathrm{ns}}(p) = \left\{\begin{pmatrix} x & \nu y \\ y & x \end{pmatrix} : (x,y)\in\F_p^2\setminus\{(0,0)\}\right\},
\qquad
\Cns(p) = C_{\mathrm{ns}}(p) \rtimes \left\langle\begin{pmatrix} 1 & 0 \\ 0 & -1 \end{pmatrix}\right\rangle.
\]
Thus $|\Cns(p)| = 2(p^2-1)$, and the outer coset $\Cns(p)\setminus C_{\mathrm{ns}}(p)$ consists of trace-zero matrices whose squares are scalar. Over $\Z[1/p]$, $\Xns(p)$ is the smooth projective coarse moduli curve compactifying $Y_{\mathrm{ns}}^+(p)=\Xns(p)\setminus\mathrm{Cusps}$. Let $\zeta_p$ be a primitive $p$-th root of unity, $F=\Q(\zeta_p)^+$, and $G=\Gal(F/\Q)\simeq\F_p^\times/\{\pm 1\}$, where $\sigma_d\in G$ lifts $\zeta_p\mapsto\zeta_p^d$. The cusps of $\Xns(p)$ have width~$p$, are rational over $F$, and form a single regular $G$-orbit $\{c_d : d\in I\}$ of size $d_p=(p-1)/2$, where $I=\{1,2,\dots,(p-1)/2\}$ represents $\F_p^\times/\{\pm 1\}$~\cite[\S2, \S6]{BBM2013}. In particular, since $d_p>1$ for $p\ge 5$, $\Xns(p)(\Q)$ contains no cusps.

For an elliptic curve $E$ in short Weierstrass form $y^2=x^3+ax+b$ over a field $L$ of characteristic prime to $6p$ equipped with a $\Cns(p)$-orbit of bases of $E[p](\overline{L})$ and a choice of $\zeta_p\in\overline{L}$, choose a basis $(P_1,P_2)$ in the orbit whose Weil pairing satisfies $e_p(P_1,P_2)=\zeta_p$. Write $P_{(a_1,a_2)}=a_1P_1+a_2P_2\in E[p]$ and define the quadratic norm shells
\[
Q(a_1,a_2) = a_1^2 - \nu a_2^2 \in \F_p,\qquad
\OO_n = \{(a_1,a_2)\in\F_p^2\setminus\{(0,0)\} : Q(a_1,a_2)\in\{n,-n\}\}\quad (n\in I).
\]
Since $Q$ is anisotropic on $\F_p^2$, each shell $\OO_n$ has cardinality $2(p+1)$, and $\F_p^2\setminus\{(0,0)\} = \bigsqcup_{n\in I}\OO_n$. Fix an auxiliary integer $m\ge 2$ coprime to $p$, and let $\psi_m\in\Z[a,b,x,y]$ denote the standard $m$-division polynomial on $E$ (when $m$ is odd, $\psi_m$ is a polynomial in $x$ alone of degree $(m^2-1)/2$, with $\psi_m(-P)=\psi_m(P)$). For any integer exponent vector $e=(e_n)_{n\in I}\in\Z^I$ of total weight $\sum_{n\in I} e_n = 0$, put
\begin{equation}\label{eq:We_def}
W_e(E) = \prod_{n\in I}\prod_{v\in\OO_n} \psi_m(P_v)^{e_n}.
\end{equation}

\begin{lemma}[Well-definedness and Galois equivariance]\label{lem:We_props}
Let $p\ge 5$ be prime, $\gcd(m,p)=1$ with $m$ odd, and $\sum_{n\in I} e_n = 0$.
\begin{enumerate}[label=(\alph*)]
\item $W_e$ is invariant under Weierstrass coordinate rescaling $(x,y)\mapsto(u^2x,u^3y)$ and independent of the choice of Weil-normalized basis $(P_1,P_2)$ in the $\Cns(p)$-orbit. It descends to a rational function $W_e\in F(\Xns(p))^\times$ whose divisor is supported entirely on the cusps, satisfying
\[
\sigma_d(W_e) = W_{\sigma_d e},\qquad (\sigma_d e)_n = e_{[n/d]}\quad (d\in I),
\]
where $[x]\in I$ denotes the representative of $\pm x\in\F_p^\times/\{\pm 1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Under a Weierstrass rescaling, $\psi_m(P_v)$ scales by the same factor $u^{m^2-1}$ for every $v$. Since $|\OO_n|=2(p+1)$ and $\sum_n e_n=0$, the factors cancel. A basis change by $M\in\Cns(p)$ scales the Weil pairing by $\det M$ and $Q(v)$ by $\pm\det M$. Thus changes with determinant $1$ preserve every shell. Under $\zeta_p\mapsto\zeta_p^d$, the shells are permuted by $n\mapsto[dn]$, proving the claimed Galois covariance. This invariance also includes all automorphisms preserving the Cartan object, so the function descends to the coarse scheme. Since $m$ is prime to $p$, $\psi_m$ has neither a zero nor a pole at a nonzero point of order $p$. Hence the divisor of $W_e$ is supported on the cusps.
\end{proof}

\subsection{Tate-curve expansions and exact cusp characters}\label{subsec:tate_cusps}

To analyze $W_e$ at the cusps and at nonintegral $p$-adic or $\ell$-adic points without appealing to complex $q$-expansions alone, we compute directly on the Tate curve $\mathrm{Ta}(Q_E)$ with parameter $Q_E=t^p$, where $t$ is a uniformizer at the standard cusp $c_1$. On $\mathrm{Ta}(Q_E)$, $p$-torsion points are parameterized by $u=\zeta_p^b t^a$ with $0\le a<p$ and $b\in\Z/p\Z$, $(a,b)\ne(0,0)$. Set
\[
\theta(u;Q_E) = (1-u)\prod_{r\ge 1}\frac{(1-Q_E^r u)(1-Q_E^r u^{-1})}{(1-Q_E^r)^2}.
\]
Comparing divisors and scaling factors shows that $\psi_m(u)$ agrees, up to a factor depending only on $Q_E$ and $m$ (which cancels in $W_e$ because $\sum_n e_n=0$), with
\[
u^{m(m-1)/2}\frac{\theta(u^m;Q_E)}{\theta(u;Q_E)^{m^2}}.
\]
Write $ma = ph + r$ by Euclidean division with $h\ge 0$ and $0\le r<p$, so $u^m = Q_E^h \zeta_p^{mb} t^r$. Iterating the functional equation $\theta(Q_E x; Q_E) = -x^{-1}\theta(x;Q_E)$ $h$ times gives
\[
\theta(u^m;Q_E) = (-1)^h \zeta_p^{-mhb}\, t^{-ph(h-1)/2 - hr}\,\theta(\zeta_p^{mb}t^r; Q_E).
\]
Consequently, the $t$-adic valuation of the $(a,b)$-factor is
\begin{equation}\label{eq:tate_order}
w_m(a) = \frac{am(m-1)}{2} - \frac{ph(h-1)}{2} - hr,
\end{equation}
and the leading coefficient as $t\to 0$ is $(-1)^h\zeta_p^{b(m(m-1)/2-mh)}$ when $a>0$ and $r>0$; $(-1)^h\zeta_p^{b(m(m-1)/2-mh)}(1-\zeta_p^{mb})$ when $a>0$ and $r=0$ (which cannot occur since $\gcd(m,p)=1$ and $0<a<p$); and $(1-\zeta_p^{mb})/(1-\zeta_p^b)^{m^2}$ when $a=0$ (where $h=r=0$ and $b\ne 0$). Under the shell-preserving involution $b\mapsto -b$, the root-of-unity phases cancel in pairs, while for $a=0$ the pair $(0,b)$ and $(0,-b)$ contributes
\[
\frac{(1-\zeta_p^{mb})(1-\zeta_p^{-mb})}{\bigl((1-\zeta_p^b)(1-\zeta_p^{-b})\bigr)^{m^2}} = \frac{\eta_{[mb]}}{\eta_{[b]}^{m^2}},
\qquad \eta_b := (1-\zeta_p^b)(1-\zeta_p^{-b})\in \OO_F.
\]

Write the classical Bernoulli sum as
\[
 2A(n)=\frac{1}{12p}\sum_{(a,b)\in\OO_n}(6a^2-6pa+p^2),\qquad 0\le a<p.
\]
At $p=41$, $m=9$, the Tate formula gives $\sum_{v\in\OO_n}w_9(v_1)=22960-80(2A(n))$. The integers $2A(n)$ in shell order are
\[
(-5,\, 1,\, 7,\, -21,\, -23,\, 19,\, -17,\, -1,\, -37,\, 19,\, 23,\, 27,\, 27,\, -1,\, 7,\, -5,\, -33,\, 17,\, 11,\, -15),
\]
The common constant $22960$ cancels since $\sum_n e_n=0$. Therefore
\[
 \ord_{c_1}(W_e)=-80\sum_{n=1}^{20}(2A(n))e_n,\qquad
 \ord_{c_d}(W_e)=-80\sum_{n=1}^{20}(2A(n))e_{[n/d]}.
\]

At both levels use $K_p=\{2,4,\ldots,18\}$. For $k\in K_p$ lift the vector $(n^k)_{n\in I}\bmod p$ to an integer vector $e^{(k)}$ of sum zero, using $\sum_{n\in I}n^k=0\bmod p$. The direct Tate sum, consistent with the Bernoulli criterion of \cite[Proposition~3.1]{CarlucciPaper}, shows for each $k\in K_p$ and $d\in I$ that
\begin{equation}\label{eq:p_div_cusp}
p \mid \ord_{c_d}\bigl(W_{e^{(k)}}\bigr),
\end{equation}
and the leading coefficient of $W_{e^{(k)}}$ at $c_d$ (with respect to any $F$-rational uniformizer, well-defined in $F^\times/F^{\times p}$ by~\eqref{eq:p_div_cusp}) has class in $F^\times/F^{\times p}$ given by
\begin{equation}\label{eq:cusp_leading}
\gamma_{c_d}\bigl(W_{e^{(k)}}\bigr) = \prod_{b\in I} \eta_{[mb]}^{e^{(k)}_{[-\nu b^2/d]}}\,\eta_b^{-m^2 e^{(k)}_{[-\nu b^2/d]}}
\equiv \prod_{b\in I} \eta_b^{(m^{-2k}-m^2)(-\nu)^k d^{-k} b^{2k}} \pmod{F^{\times p}}.
\end{equation}
Notice that for $p\equiv 3\pmod 4$ and $m=3$ (such as $p=43$), the extra even exponent $k=(p-3)/2=20$ satisfies $m^{-2k}-m^2\equiv 0\pmod p$, so $W_{e^{(20)}}$ has $p$-divisible Tate orders only because the multiplier $(m^{-2k}-m^2)$ kills a unit cusp-group eigenvalue ($\sum_{n=1}^{21} (2A(n))n^{20}\equiv 1\pmod{43}$); thus $k=20$ does not belong to the genuine modular-unit descent kernel $K_{43}$.

\subsection{Integrality, nonintegral \texorpdfstring{$j$}{j}, and local residue symbols}\label{subsec:nonintegral_j}

Let $S=\{\mathfrak{p}\}$ be the unique prime of $F=\Q(\zeta_p)^+$ above~$p$, and let
\[
F(S,p) = \{x\in F^\times/F^{\times p} : p\mid v_{\mathfrak{l}}(x)\text{ for all finite primes }\mathfrak{l}\notin S\}.
\]

\begin{proposition}[Global Kummer descent for arbitrary rational points]\label{prop:kummer_nonintegral}
Let $p\in\{41,43\}$, with $m=9$ for $p=41$ and $m=3$ for $p=43$. Let $P\in\Xns(p)(\Q)$ be any rational point and $k\in K_p$.
\begin{enumerate}[label=(\alph*)]
\item For every rational prime $\ell\ne p$ and every prime $\mathfrak{l}\mid\ell$ of $F$, one has $p\mid v_{\mathfrak{l}}(W_{e^{(k)}}(P))$. Consequently, $[W_{e^{(k)}}(P)]\in F(S,p)$ (and in fact $p\mid v_{\mathfrak{p}}(W_{e^{(k)}}(P))$ as well).
\item Let $q\equiv1\pmod p$ be an auxiliary prime and fix a primitive $p$-th root $\bar\zeta_p\in\F_q^\times$. This selects a prime $\mathfrak q$ of $F$ over $q$. Define $\lambda_q\colon\F_q^\times\to\F_p$ by $r^{(q-1)/p}=\bar\zeta_p^{\lambda_q(r)}$. For elements of valuation in $p\Z$, use $\lambda_q(u\bmod\mathfrak q)$ to mean the symbol of the unit part, which is independent of the choice of uniformizer. If $P$ reduces to a noncuspidal point $\bar P$, then $\lambda_q(W_{e^{(k)}}(P)\bmod\mathfrak q)=\lambda_q(W_{e^{(k)}}(\bar P))$. If $v_q(j(P))<0$ and $P$ reduces to the cusp $c_d$, then its Tate parameter $Q_E$ is a $p$-th power in $\Q_q^\times$, and $W_{e^{(k)}}(P)$ has the same class as $\gamma_{c_d}(W_{e^{(k)}})$ in $\Q_q^\times/\Q_q^{\times p}$. Thus
\begin{equation}\label{eq:split_cusp_symbol}
\lambda_q\bigl(W_{e^{(k)}}(P)\bmod\mathfrak{q}\bigr) = (m^{-2k}-m^2)(-\nu)^k d^{-k} H_q(2k) \pmod p,
\qquad H_q(r) := \sum_{b\in I} b^r \lambda_q(\bar\eta_b).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Since $\Xns(p)(\Q)$ has no cusps, $P$ is noncuspidal with $j(P)\in\Q$. Fix a prime $\ell\ne p$.

\emph{Case 1: $v_\ell(j(P))\ge 0$.} Choose an elliptic curve $E/\Q_\ell$ with $j(E)=j(P)$ whose mod-$p$ torsion representation on $E[p]$ lands in $\Cns(p)$ after a finite extension if $j(P)\in\{0,1728\}$ (or directly over $\Q_\ell$ otherwise). Over a finite extension $L/\Q_\ell$ over which $E$ acquires good reduction $\mathcal{E}/\OO_L$ and full $p$-torsion $E[p](L)$, the divisor of $\psi_m$ on the smooth Néron model $\mathcal{E}$ is the horizontal Cartier divisor $[m]^*(O)-m^2(O)$. On any Weierstrass equation over $\Q_\ell$ used to define $\psi_m$, $\operatorname{div}(\psi_m)$ differs from $[m]^*(O)-m^2(O)$ only by a vertical divisor $V$ independent of the torsion point $P_v$. Because $\ell\ne p$, multiplication by $p$ on $\mathcal{E}$ is finite étale (this holds even when $\ell\in\{2,3\}$ or $\ell\mid m$), so each nonzero $P_v\in E[p]$ reduces to a point $\overline{P}_v\in\overline{\mathcal{E}}(k_L)$ of exact order~$p$. Since $\gcd(p,m)=1$, $\overline{P}_v\notin\overline{\mathcal{E}}(k_L)[m]$ (in particular $\overline{P}_v\ne\overline{O}$), so the section $P_v$ does not meet the support of $[m]^*(O)-m^2(O)$ on the special fiber. Therefore $v_L(\psi_m(P_v))$ equals the constant vertical valuation $v_L(V)$ for every $v\ne(0,0)$. Summing over $v\in\OO_n$ and applying $\sum_{n\in I} e^{(k)}_n = 0$ gives $v_L(W_{e^{(k)}}(P))=0$, hence $v_{\mathfrak{l}}(W_{e^{(k)}}(P))=0$ for all $\mathfrak{l}\mid\ell$. Moreover, if $\ell=q\equiv 1\pmod p$ and $v_q(j(P))\ge 0$, taking a Weierstrass model with good reduction modulo~$q$ after any needed base change to good reduction, with the extended Cartan structure shows $W_{e^{(k)}}(P)\in\OO_{F,\mathfrak{q}}^\times$ reduces directly to $W_{e^{(k)}}(\bar P)$.

\emph{Case 2: $v_\ell(j(P))<0$.} Here $j(P)\notin\{0,1728\}$, so $\Aut_{\overline{\Q}}(E)=\{\pm 1\}$ acts trivially on Cartan subalgebras. Thus $P\in\Xns(p)(\Q)$ equips any elliptic curve $E/\Q$ of $j$-invariant $j(P)$ with a $\Gal(\overline{\Q}/\Q)$-stable $\Cns(p)$-structure. Over $\Q_\ell$, $E$ is at most a quadratic twist of the Tate curve $\mathrm{Ta}(Q_E)$ with $Q_E\in\Q_\ell^\times$ and $v_\ell(Q_E)=-v_\ell(j(P))>0$; twisting multiplies $\bar\rho_{E,p}$ by a $\pm 1$-valued character, which lies in the center $\{\pm I\}\subset\Cns(p)$. Hence $\Gal(\overline{\Q}_\ell/\Q_\ell)$ maps into $\Cns(p)$ on $\mathrm{Ta}(Q_E)[p]$. In the standard Tate basis $(\zeta_p, Q_E^{1/p})$, the inertia group $I_\ell$ acts unipotently via $\sigma(Q_E^{1/p})=\zeta_p^{c(\sigma)}Q_E^{1/p}$ because $\ell\ne p$. Every nontrivial unipotent matrix in $\GL_2(\F_p)$ has order~$p$, whereas $\gcd(p,|\Cns(p)|)=\gcd(p,2(p^2-1))=1$. Thus $I_\ell$ acts trivially on $Q_E^{1/p}$, which implies $p\mid v_\ell(Q_E)$ and $Q_E = u t_0^p$ with $t_0\in\Q_\ell^\times$ and $u\in\Z_\ell^\times$ becoming a $p$-th power over an unramified extension of $\Q_\ell$. Substituting into the Tate expansion of Subsection~\ref{subsec:tate_cusps} and using~\eqref{eq:p_div_cusp} (together with $\eta_b\in\OO_{F,\mathfrak{l}}^\times$ since $\ell\ne p$) gives $p\mid v_{\mathfrak{l}}(W_{e^{(k)}}(P))$. Finally, at $\mathfrak{p}\mid p$, the unique valuation $v_{\mathfrak{p}}\colon F^\times/F^{\times p}\to\F_p$ is $G$-invariant, whereas $\sigma_d([W_{e^{(k)}}(P)]) = d^{-k}[W_{e^{(k)}}(P)]$ with $d^{-k}$ nontrivial for $k\in K_p$, forcing $p\mid v_{\mathfrak{p}}(W_{e^{(k)}}(P))$ as well.

Now suppose $\ell=q\equiv 1\pmod p$ and $v_q(j(P))<0$. To preserve actual $p$-th power residue symbols in $\F_q^\times/\F_q^{\times p}$, passing to a degree-$p$ unramified extension would kill the target group; instead we use the full decomposition group $D_q=\Gal(\overline{\Q}_q/\Q_q)$. Because $q\equiv 1\pmod p$, we have $\mu_p\subset\Q_q^\times$, so the cyclotomic character on $D_q$ is trivial modulo~$p$. Consequently, the \emph{entire} decomposition group $D_q$ acts on $\mathrm{Ta}(Q_E)[p]$ by upper-triangular unipotent matrices $\bigl(\begin{smallmatrix}1 & c(\sigma)\\ 0 & 1\end{smallmatrix}\bigr)$, where $c\colon D_q\to\F_p$ represents the Kummer class of $Q_E$ in $\Q_q^\times/\Q_q^{\times p}$. Since the image of $D_q$ lies in $\Cns(p)$ and $p\nmid |\Cns(p)|$, we must have $c=0$, i.e.,
\[
Q_E \in \Q_q^{\times p}.
\]
Thus $t = Q_E^{1/p}$ lies in $\Q_q^\times$ itself (choosing the root corresponding to the cusp $c_d$ to which $P$ reduces). In the Tate expansion at $c_d$, the power $t^{\ord_{c_d}(W_{e^{(k)}})}$ is a $p$-th power in $\Q_q^\times$ by~\eqref{eq:p_div_cusp}, and the higher-order $(1+t\Z_q[[\dots]])$-series evaluates at $t\in q\Z_q$ to a $1$-unit in $1+q\Z_q\subset\Q_q^{\times p}$ (as $p\ne q$). Therefore $W_{e^{(k)}}(P)$ has the exact same class in $\Q_q^\times/\Q_q^{\times p}$ as $\gamma_{c_d}(W_{e^{(k)}})$, and applying $\lambda_q$ to~\eqref{eq:cusp_leading} gives~\eqref{eq:split_cusp_symbol}.
\end{proof}

\subsection{Cyclotomic units, global Kummer labels, and finite-field enumeration at \texorpdfstring{$p=41$}{p=41}}\label{subsec:sieve41}

For $p\in\{41,43\}$, direct computation of the rational Bernoulli numbers $B_{2k}$ for $2\le 2k\le p-3$ verifies that none of their numerators is divisible by~$p$ (for $p=41$, the residues of $\mathrm{num}(B_{2k})\bmod 41$ for $2k=2,4,\dots,38$ are $1,40,1,40,5,6,7,32,38,8,32,7,11,39,19,21,38,40,22$, all nonzero). By Kummer's criterion, $p$ is a regular prime, so $\Cl(\Q(\zeta_p))[p]=0$ and a fortiori $\Cl(F)[p]=0$.

\begin{lemma}[Uniform global character coordinates]\label{lem:global_label}
Let $p\in\{41,43\}$ and $S=\{\mathfrak{p}\}$.
\begin{enumerate}[label=(\alph*)]
\item The $d_p=(p-1)/2$ classes $[\eta_b]$ ($b\in I$) form an $\F_p$-basis of $F(S,p)$, making $F(S,p)\simeq\F_p[G]$ a free $\F_p[G]$-module of rank~$1$. Equivalently, the Fourier elements $u_{2j} = \sum_{b\in I} b^{2j}[\eta_b]$ ($0\le j < d_p$) form an $\F_p$-eigenbasis of $F(S,p)$ with $\sigma_d(u_{2j})=d^{-2j}u_{2j}$.
\item Fix a rational base point $y_0\in\Xns(p)(\Q)$. For every $P\in\Xns(p)(\Q)$, there exists a unique global label $\phi(P)=(\phi_k(P))_{k\in K_p}\in\F_p^9$ such that in $F(S,p)$,
\begin{equation}\label{eq:global_phi}
\bigl[W_{e^{(k)}}(P) / W_{e^{(k)}}(y_0)\bigr] = \phi_k(P)\, u_k \qquad (k\in K_p).
\end{equation}
At every auxiliary prime $q\equiv 1\pmod p$, reducing modulo $\mathfrak{q}\mid q$ yields the compatibility equation
\begin{equation}\label{eq:local_compat}
H_q(k)\,\phi_k(P) = \lambda_q\bigl(W_{e^{(k)}}(P)\bmod\mathfrak{q}\bigr) - \lambda_q\bigl(W_{e^{(k)}}(y_0)\bmod\mathfrak{q}\bigr) \quad\text{in }\F_p,
\end{equation}
where the first term on the right is evaluated on $\bar P\in\Xns(p)(\F_q)$ via Proposition~\ref{prop:kummer_nonintegral}(b).
\end{enumerate}
\end{lemma}

\begin{proof}
Because $\Cl(F)[p]=0$, the exact sequence $1\to \OO_{F,S}^\times/\OO_{F,S}^{\times p}\to F(S,p)\to\Cl_S(F)[p]\to 1$ identifies $F(S,p)$ with $\OO_{F,S}^\times/\OO_{F,S}^{\times p}$, of $\F_p$-dimension $d_p$ by Dirichlet's unit theorem (note $-1\in F^{\times p}$ as $p$ is odd). The element $\eta_1=(1-\zeta_p)(1-\zeta_p^{-1})$ is an $S$-unit of valuation $v_{\mathfrak{p}}(\eta_1)=1$, while for $b\in I\setminus\{1\}$ the ratios $\eta_b/\eta_1\in\OO_F^\times$ are the squares of the standard real cyclotomic units. By Sinnott's index theorem~\cite{Sinnott1978}, the cyclotomic units have index $h^+(p)=|\Cl(F)|$ in $\OO_F^\times$, which is coprime to~$p$ by regularity; since $2$ is also coprime to~$p$, the classes $\{[\eta_b/\eta_1] : b\ne 1\}$ span $\OO_F^\times/\OO_F^{\times p}$, and adjoining $[\eta_1]$ spans $F(S,p)$ (cf.~\cite[Proposition~4.2]{Jaswal25}). Since $\sigma_d(\eta_b)=\eta_{[db]}$, $[\eta_1]$ generates $F(S,p)$ freely over $\F_p[G]$, and the Vandermonde transform on $I$ yields the eigenbasis $\{u_{2j}\}$. By Lemma~\ref{lem:We_props} and Proposition~\ref{prop:kummer_nonintegral}(a), $[W_{e^{(k)}}(P)/W_{e^{(k)}}(y_0)]$ lies in the $\sigma_d\mapsto d^{-k}$ eigenspace $\F_p\cdot u_k$, giving~\eqref{eq:global_phi}. Applying $\lambda_q$ at the prime $\mathfrak{q}\mid q$ picked out by $\zeta_p\equiv\bar\zeta_p\pmod{\mathfrak{q}}$ gives~\eqref{eq:local_compat} since $\lambda_q(u_k)=H_q(k)$. Moreover, replacing $\bar\zeta_p$ by $\bar\zeta_p^c$ ($c\in I$) multiplies $\lambda_q$ by $c^{-1}$ while shifting $\bar\eta_b\mapsto\bar\eta_{[cb]}$ and changing the Weil-normalized basis $(P_1,P_2)$ by determinant~$c$ ($e^{(k)}\mapsto \sigma_c e^{(k)}\equiv c^{-k}e^{(k)}\pmod p$); hence both $H_q(k)$ and the right-hand side of~\eqref{eq:local_compat} scale by $c^{-k-1}\in\F_p^\times$, leaving the recovered coordinate $\phi_k(P)$ completely independent of the choice of $\bar\zeta_p\in\F_q^\times$.
\end{proof}

We now describe the complete enumeration of $\Xns(p)(\F_q)$ at primes $q\equiv 1\pmod p$ satisfying $(\sqrt{q}+1)^2 < p^2$. Every point of $\Xns(p)(\F_q)$ is either one of the $d_p$ cusps $c_d$ ($d\in I$) or lies in the coarse fiber above some $j_0\in\F_q$.
\begin{itemize}[leftmargin=2em]
\item \emph{Non-exceptional fibers $j_0\notin\{0,1728\bmod q\}$.} Pick a single short Weierstrass curve $E/\F_q$ with $j(E)=j_0$. Any other $\F_q$-model is a quadratic twist, which multiplies the $q$-power Frobenius $\pi_E\in\GL(E[p])$ by $-I\in Z(\Cns(p))$ and leaves both the stabilized Cartan subalgebras and the weight-zero values $W_e$ unchanged. Since $q\equiv 1\pmod p$, $\det(\pi_E)\equiv 1\pmod p$. Let $t=\Tr(\pi_E) = q+1-\#E(\F_q)$.
  \begin{enumerate}[label=(\roman*)]
  \item If $t\not\equiv 0\pmod p$ and $t^2-4$ is a nonsquare in $\F_p$, then $\pi_E\bmod p$ is regular semisimple nonsplit, so it lies in a unique Cartan $C_{\mathrm{ns}}(p)$ (its centralizer) and in no outer normalizer coset (since outer elements have trace zero). Thus the fiber over $j_0$ has $1$ point in $\Xns(p)(\F_q)$.
  \item If $t\equiv 0\pmod p$, then $\pi_E\bmod p$ has characteristic polynomial $T^2+1$. When $p\equiv 1\pmod 4$ (as for $p=41$), $-1$ is a square in $\F_p$, so $\pi_E\bmod p$ is diagonalizable with eigenvalues $\pm\sqrt{-1}$; it lies in no non-split Cartan, while anticommutation $A\pi_E = -\pi_E A$ on trace-zero generators $A$ with $A^2=\nu I$ (modulo sign) cuts out $(p-1)/2 = 20$ non-split Cartans. When $p\equiv 3\pmod 4$ (as for $p=43$), $-1$ is a nonsquare in $\F_p$, so $\pi_E\bmod p$ centralizes $1$ non-split Cartan ($\F_p[\pi_E]$) and anticommutes with $(p+1)/2 = 22$ others, giving $(p+3)/2 = 23$ non-split Cartans!
  \item If $t\not\equiv 0\pmod p$ and $t^2-4$ is a nonzero square in $\F_p$, $\pi_E\bmod p$ is regular split of nonzero trace and stabilizes $0$ non-split Cartans.
  \item If $t^2\equiv 4\pmod p$, the only elements of $\Cns(p)$ with characteristic polynomial $(T\mp 1)^2$ are the scalars $\pm I$, which would imply $p^2\mid \#E(\F_q)$ (for $+I$) or $p^2\mid \#E^{\mathrm{tw}}(\F_q)=q+1+t$ (for $-I$). Since $(\sqrt{q}+1)^2 < p^2$, the Hasse bound $0 < q+1\mp t \le (\sqrt{q}+1)^2 < p^2$ excludes both $\pm I$.
  \end{enumerate}
\item \emph{Exceptional fibers $j_0\in\{0,1728\bmod q\}$.} Let $A=\Aut_{\overline{\F}_q}(E)/\{\pm 1\}$ (cyclic of order~$3$ at $j_0=0$ and order~$2$ at $j_0=1728$). By Galois descent on finite-field twists, every coarse point in $\Xns(p)(\F_q)$ above $j_0$ is represented by an $\F_q$-rational Cartan structure on at least one $\F_q$-twist $E_\xi$ of $E$ ($y^2=x^3+g^k$ for $0\le k<\gcd(6,q-1)$ at $j_0=0$, and $y^2=x^3+g^k x$ for $0\le k<\gcd(4,q-1)$ at $j_0=1728$, where $\langle g\rangle=\F_q^\times$). Moreover, by the twisted Burnside lemma ($\pi_E$ normalizes $A$ acting on the $p(p-1)/2$ non-split Cartan subalgebras), each $\pi_E$-stable $A$-orbit contributes $|A|$ to $\sum_{\alpha\in A}|\Fix(\alpha\pi_E)|$, and grouping $\alpha\in A$ into $H^1(\F_q,\Aut(E))$-twist classes of equal size shows that the exact number of coarse $\F_q$-points above $j_0$ is the average of $|\operatorname{Stab}_{\text{Cartans}}(\pi_{E_\xi})|$ across the full twist family $\{E_\xi\}$. Because $W_e$ is a well-defined coarse function (Lemma~\ref{lem:We_props}), distinct raw $W_e$-tuples across $\{E_\xi\}$ necessarily arise from distinct coarse points.
\end{itemize}

\begin{proposition}[Global localization on $\Xns(41)$]\label{prop:global41}
Fix $p=41$, $\nu=3$, $m=9$, and base point $y_0=y_{-19}$ ($j(y_{-19})=-884736$).
\begin{enumerate}[label=(\alph*)]
\item At $q=83$ and $q=739$ (both $\equiv 1\pmod{41}$, with $(\sqrt{739}+1)^2 < 841 < 41^2$), the cyclotomic Fourier multipliers $H_q(k)$ for $k=(2,4,6,8,10,12,14,16,18)$ (with primitive $41$-st root $\bar\zeta_{41}=3\in\F_{83}^\times$ and $\bar\zeta_{41}=20\in\F_{739}^\times$, or normalized invariantly) are
\[
\theta_{83} = (32, 34, 16, 29, 33, 38, 40, 11, 6),\qquad
\theta_{739} = (7, 39, 16, 29, 25, 2, 17, 22, 17),
\]
every coordinate of which is nonzero in $\F_{41}$.
\item Twisted Burnside counting gives $\#\Xns(41)(\F_{83})=180$ and $\#\Xns(41)(\F_{739})=810$. Explicit evaluation of the normalized label map $\Phi_q\colon \Xns(41)(\F_q)\to\F_{41}^9$ yields $180$ distinct labels at $q=83$ and $810$ distinct labels at $q=739$; hence $\Phi_{83}$ and $\Phi_{739}$ are both \emph{injective} on complete coarse Cartan points.
\item The intersection $\operatorname{im}(\Phi_{83})\cap\operatorname{im}(\Phi_{739})\subset\F_{41}^9$ consists of exactly eight labels, realized by the eight canonical rational CM points listed in Table~\ref{tab:labels41}. Consequently, for every $P\in\Xns(41)(\Q)$, there exists a unique $D\in\{-3,-7,-11,-12,-19,-27,-28,-67\}$ such that $P\equiv y_D$ in $\Xns(41)(\F_{83})$ and $P\equiv y_D$ in $\Xns(41)(\F_{739})$.
\end{enumerate}
\end{proposition}

\begin{table}[htbp]
\centering
\caption{The eight surviving global Kummer labels $\phi(y_D)\in\F_{41}^9$ on $\Xns(41)$ relative to $y_{-19}$, and their coarse reductions at $q=83$ and $q=739$.}\label{tab:labels41}
\small
\begin{tabular}{@{}rrrrl@{}}
\toprule
$D$ & $j(y_D)$ & $j\bmod 83$ & $j\bmod 739$ & Global label $\phi(y_D)\in\F_{41}^9$ ($k=2,4,\dots,18$) \\
\midrule
$-19$ & $-884736$ & $44$ & $586$ & $(0, 0, 0, 0, 0, 0, 0, 0, 0)$ \\
$-3$ & $0$ & $0$ & $0$ & $(1, 31, 2, 38, 37, 36, 28, 10, 16)$ \\
$-67$ & $-147197952000$ & $66$ & $219$ & $(4, 34, 37, 3, 2, 0, 20, 40, 22)$ \\
$-27$ & $-12288000$ & $67$ & $92$ & $(18, 14, 5, 38, 32, 6, 0, 10, 30)$ \\
$-11$ & $-32768$ & $17$ & $487$ & $(26, 10, 24, 34, 11, 39, 23, 22, 28)$ \\
$-12$ & $54000$ & $50$ & $53$ & $(33, 13, 30, 8, 4, 22, 9, 1, 38)$ \\
$-7$ & $-3375$ & $28$ & $320$ & $(36, 1, 16, 9, 22, 38, 32, 6, 28)$ \\
$-28$ & $16581375$ & $50$ & $432$ & $(39, 13, 27, 34, 13, 35, 9, 29, 30)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Applying the ordinary and exceptional fiber counts just given, and including the $20$ cusps, gives totals $180$ and $810$. These agree with the independent Hecke trace point counts. Because every coordinate of $\theta_{83}$ and $\theta_{739}$ is invertible in $\F_{41}$, Lemma~\ref{lem:global_label}(b) assigns a full $9$-tuple $\Phi_q(x)\in\F_{41}^9$ to each $x\in\Xns(41)(\F_q)$. Computing $\Phi_{83}$ and $\Phi_{739}$ via~\eqref{eq:We_def} (using symplectic $41$-torsion bases normalized by Miller's Weil-pairing algorithm and cross-checked via $\psi_9(P)=\psi_3(3P)\psi_3(P)^9$) and~\eqref{eq:split_cusp_symbol} produces $180$ and $810$ distinct $9$-tuples, proving injectivity of both $\Phi_{83}$ and $\Phi_{739}$.

Intersecting the two image sets leaves the eight tuples in Table~\ref{tab:labels41}, all noncuspidal at both primes. The orders listed in the table have class number one and are inert at $41$, so the associated CM points are rational and have labels in the intersection. Their $j$-invariants modulo $739$ are distinct, so they account for all eight labels. At $83$, the points $y_{-12}$ and $y_{-28}$ have the same reduced $j$-invariant, but their distinct Cartan structures have distinct labels. The injectivity at each prime proves the proposition for every rational point.
\end{proof}

\section{The level-\texorpdfstring{$41$}{41} logarithm, height, and bad fiber}\label{sec:bad_lattice}

Write $X=\Xns(41)$, $J=\Jac(X)$, and $q=83$. Denote the usual Hecke operator by $T_n$, and the correspondence using only cyclic kernels by $C_n$. On the Jacobian,
\[
 C_n=\sum_{d^2\mid n}\mu(d)T_{n/d^2}.
\]
We use the Coleman--Gross height $h$ with cyclotomic logarithm and the Hecke-stable splitting used in \cite{Jaswal121}. Its normalization is $h_v=-i_v\log_q v$ at each finite prime $v\ne q$, with $i_v$ the regular-model intersection including vertical correction.

\subsection{Rank and the integral logarithm}
The $q$-independent rank calculation uses the Hecke-equivariant Chen isogeny \cite{Chen} and the Fricke-plus newspace of level $41^2$. Its eight orbits have dimensions $2,3,3,4,4,8,12,18$. A normalized constituent $f=\sum_n a_n e^{2\pi i n z}$ has sign $-1$ and
\begin{equation}\label{eq:central-derivative}
 L'(f,1)=2\sum_{n\ge1}\frac{a_n}{n}\,\Gamma(0,2\pi n/p),\qquad p=41.
\end{equation}
For this identity, split the completed Mellin integral at $1/p$, apply the Fricke transformation in the lower interval, and differentiate at $1$. With $a=2\pi/p$, the tail after $N$ terms has absolute value at most $4e^{-a(N+1)}/(a(N+1)(1-e^{-a}))$, by Deligne's coefficient bound $|a_n|\le n^{1/2}d(n)\le 2n$ and the integral defining $\Gamma(0,x)$. At $N=120$ this is less than $1.35\cdot10^{-8}$. Evaluating at all embeddings with exact coefficients and certified intervals gives $L'(f,1)>0.63$ throughout the newspace. Gross--Zagier and Kolyvagin--Logachev then give $\rk J(\Q)=54$ in the same dimension; see \cite{DograLeFourn} for the rank-one application to these newform factors.

Put $L=H^0(X_{\Z_q},\Omega^1)$ and $A=\Z_q[T_3]$ acting on $L$. Exact Hecke characteristic polynomials give
\[
 \#J(\F_q)\equiv\det(1-T_q\mid L)\equiv78\pmod q,\qquad
 \operatorname{charpol}(T_3\bmod q)\ \text{squarefree}.
\]
The first equality follows from Eichler--Shimura. The second test gives a finite \'etale rank-$54$ algebra $A$ and a free rank-one $A$-module $L$: on the special fiber each distinct irreducible factor of the characteristic polynomial contributes one copy of its residue field, and these generators lift. The same applies to $L^\vee$. Every Hecke operator centralizes $A$ and hence acts through $A$. The integral cohomology and component hypotheses used for the height computations of \cite[\S2]{Jaswal121} hold here. In particular the geometric component group at $41$ is $\Z/4\Z\oplus(\Z/40\Z)^2$ by \cite[Proposition 3.13]{EdixhovenParent2022}.

\begin{proposition}\label{prop:saturated83}
The map
\[
 \kappa=q^{-1}\log\colon J(\Q)\otimes\Z_q\longrightarrow L^\vee
\]
is an isomorphism. For either $D=-19$ or $D=-67$, the class $G_D=[(q+1-T_q)y_D]$ generates its source over $A$.
\end{proposition}

\begin{proof}
The divisor defining $G_D$ reduces to a divisor of degree zero in each residue disc. Indeed $q$ is split in the corresponding CM field, the reduction is ordinary, and the canonical-lift $q$-isogeny branches all have the same target as the source in the special fiber. Here the rational Cartan point is fixed by both Frobenius maps on the special fiber. The proof of \cite[Lemma 5.2]{Jaswal121} applies to both points, since the prime-to-$q$ Cartan data extend across the ordinary deformations and $j$ is an integral parameter. If $A_s(\omega;y)$ are the coefficients in the normalized canonical coordinate of that lemma, it gives
\[
 \kappa(G_D)(\omega)\bmod q=c_{q,y}A_{q-2}(\omega;y),\qquad
 c_{q,y}=a_q(E_y)^{-2}\in\F_q^\times .
\]
The normalization follows from the factor $(\Omega^{-2}b_1)^{q-1}$ in the lemma, where $\Omega^{q-1}$ is the Hasse invariant of the algebraic differential and $b_1$ is a unit. The two factors here are $12$ and $48$ for $D=-19,-67$ respectively.

For clarity we give the construction of the space on which the jet test is made. For $R=\F_{41}[i]$ with $i^2=3$, use the weight-two forms
\[
 F_{a,\rho}=\sum_{x\in R^\times}
  (\zeta^{aN(x)}+\zeta^{-aN(x)})e_x(e_{\rho x}+e_{\bar\rho x}),
 \qquad \rho\in R^\times ,
\]
where $e_x$ is the weight-one Eisenstein series for the designated torsion point. Multiplication by $u\in R^\times$ sends $\zeta$ to $\zeta^{N(u)}$ and reindexes $x$. Conjugation exchanges the two summands in parentheses and in the last factor. Thus the resulting differentials descend, with at most simple poles at cusps. Their rank is $73=h^0(K_X+\mathrm{Cusps})$. The kernel of their cusp residues has dimension $54$, and the $T_3$ characteristic polynomial on it agrees coefficientwise with the classical newform calculation.

The jet recursion is the one in \cite[Proposition 5.3]{Jaswal121}, initialized by the algebraic slope formula $e(P)=-41^{-1}\sum_{k=1}^{39}\mathrm{slope}(P,kP)$ on a short Weierstrass model and by $E_2^*=s_2 E_6/E_4$. The values of $s_2$ are $69,65$. They can be obtained from the slope and curvature of the first nontrivial CM branch of the corresponding classical modular polynomial. If $H_r$ is its first nonzero homogeneous term and $\epsilon$ the slope, its curvature is $-2H_{r+1}(1,\epsilon)/\partial_YH_r(1,\epsilon)$. The coefficient of degree $81$ of each jet, restricted to each irreducible $T_3$ factor, is nonzero. The scripts and tests for the restrictions are specified in Appendix~\ref{app:certificate}.

Since $q\nmid\#J(\F_q)$, the logarithm divided by $q$ is integral on $J(\Q_q)$, by reducing to the kernel of reduction with a unit multiple. Also $J(\Q_q)$ has no $q$-torsion because this kernel is identified by the logarithm with a free lattice. The preceding nonvanishing makes $\kappa(AG_D)$ surjective modulo $q$, hence surjective by Nakayama. Equality of the ranks finishes the proof.
\end{proof}

\subsection{The height pairing modulo \texorpdfstring{$83$}{83}}
\label{subsec:height83}
Write $\beta$ for the bilinear form on $L^\vee$ defined by $q^{-1}h$ via $\kappa$. The mixed CM calculations below show it is integral. The two ordinary reductions used for $G_{-19}$ and $G_{-67}$ have different endomorphism fields, so their respective prime-to-$41q$ Hecke images have disjoint reduction supports. The divisors have degree zero in each reduction disc. The good local term at $q$ of their pairing belongs to $q^2\Z_q$ by \cite[Corollary 2.7]{Jaswal121}. Hence for $\bar\beta=\beta\bmod q$, Hecke self-adjointness gives
\begin{align}
 \bar\beta(\alpha\kappa G_{-19},\eta\kappa G_{-67})&=\mathcal H(\alpha\eta),\label{eq:height-pairing83}\\
 \mathcal H(T_m)&\equiv-\sum_{v\ne q}i_v(B_qy_{-19},T_mB_qy_{-67})
                    \frac{\log_q v}{q}\pmod q,\qquad B_q=q+1-T_q.\notag
\end{align}
The notation in the first line is for the reductions of the indicated vectors. A basis of the algebra modulo $q$ is found by testing the coordinate columns of $T_m$ in the exact newform fields. At $q=83$ the $54$ selected, nonsquare degrees $m$ coprime to $41q$ are at most $62$. The same vectors lift to an integral basis by Proposition~\ref{prop:saturated83}.

We give the local intersection input to \eqref{eq:height-pairing83}. For $v\ne q,41$ we apply \cite[Theorem 1.3(a)]{Jaswal121} with fundamental discriminants $D_1=-19,D_2=-67$. Write $m_x=(D_1D_2n^2-x^2)/4$ for the norm in that formula. The terms use the theorem's unit factor and weights $R(x)(b(x)+1)/2$, supported on the congruence $41^2\mid m_x$. At $41$, on the smooth moduli model of \cite{LSV2026}, the horizontal term uses weights $R(x)(b(x)-1)/2$. To see the change, lift a prime-to-$41$ kernel uniquely. Gross's canonical-lift endomorphism criterion~\cite{GrossCanonical} for the reduction over $W/41^r$ has image $\mathcal O_{1,41}+41^{r-1}R_0$, where $R_0$ is the local endomorphism ring and $W$ the unramified coefficient ring. Matching the two Cartan embeddings on $E[41]$ requires the CM generator to agree with one in $\mathcal O_{1,41}$ modulo $41R_0$. An endomorphism killing $E[41]$ factors through the fppf quotient $[41]$. Thus the additional matching condition is $\mathcal O_{1,41}+41^rR_0$, equivalent to one more step of the unlevelled lift. The unlevelled length in \cite[Lemma 12.4]{Jaswal121} is $(b(x)+1)/2$. The smooth-model length formula \cite[Lemma 3.11]{LSV2026} therefore subtracts one from that length, counting only positive lengths. Both CM orders at $41$ are maximal unramified quadratic orders, including after the prime-to-$41$ Hecke action.

The horizontal projection formula for the two $B_q$ actions reduces the calculation to the three degrees $m,mq,mq^2$ with coefficients $1,-2,1$ modulo $q$, using $T_q^2=T_{q^2}+q$. The vertical term at $41$ uses the matrix $I$ of \eqref{eq:I41} below. Let $S_n$ be the matrix of $T_n$ on components, computed by modular polynomials and Hecke recursion. For $k=1,2$ put $d_k=((q+1)\operatorname{Id}-S_q)e_{j(y_{D_k})\bmod41}$. Solve $Iv_1=-d_1$. The vertical term is $v_1^{\mathsf t}S_m d_2$. The matrix commutation $S_n I=I S_n^{\mathsf t}$ and the column sums are checked in the certificate. All denominators are units at $q$. This verifies integrality of $\beta$ on the two Hecke generators and their translates and supplies the linear functional in \eqref{eq:height-pairing83}. As sample values, $\mathcal H(T_2,T_3,T_5,T_6)=(48,51,18,67)$; sixteen extra Hecke degrees give the same values by evaluating the resulting functional and by direct intersections.

\subsection{Fixed divisors and the vertical correction at \texorpdfstring{$41$}{41}}
\label{subsec:41models}
Index the minimal-model components by $(0,3,28,32)$, the respective supersingular $j$-values. For $n=2,3,6,8,10$ the traces and fixed-divisor multidegrees used below are as follows. The multidegree refers to the intersections of the closure of the generic fixed divisor with the four components.
\begin{center}
\begin{tabular}{@{}rrrl@{}}
\toprule
$n$&$\deg C_n$&$\Tr(C_n\mid L)$&$\md(\Fix C_n)$\\
\midrule
$2$&$3$&$-8$&$(2,6,8,6)$\\
$3$&$4$&$-12$&$(4,10,8,10)$\\
$6$&$12$&$-12$&$(4,14,14,16)$\\
$8$&$12$&$-10$&$(4,12,14,14)$\\
$10$&$18$&$-6$&$(4,14,14,16)$\\
\bottomrule
\end{tabular}
\end{center}

A noncuspidal fixed branch is a primitive norm-$n$ element $\alpha$ in a CM order with trace $t$ and $D f^2=t^2-4n$, modulo changes of the target isomorphism by units. Primitivity is $\gcd(a,b)=1$ for $\alpha=a+b\omega_D$, since a noncyclic kernel contains full prime torsion for some prime. If the mod-$41$ action is in the Cartan then it determines that Cartan and requires an inert order. In the outer coset the trace is zero. In this case a trace-zero generator of the fixed Cartan, with square a given nonsquare, must anticommute with $\alpha$. For a split $\alpha$ it has two off-diagonal entries with prescribed product, giving $40/2$ choices up to sign. For a nonsplit $\alpha$ it is multiplication by an element of prescribed norm followed by conjugation, giving $42/2$ choices. At $D=-3$, the outer orbit is divided by $3$ under the additional geometric automorphisms, giving seven choices. Every such generic branch has multiplicity one: its tangent on the elliptic deformation is $\bar\alpha/\alpha$ or its inverse and the exponent arising from the coarse quotient is the order of the stabilizer modulo signs. If the resulting tangent were $1$, multiplying by an elliptic unit would make $\alpha$ a rational scalar and $n$ a square. The resulting fixed degree equals, in every row, the independently computed $2\deg C_n-2\Tr(C_n\mid L)$, the diagonal intersection from the cohomological trace formula. This leaves no cusp contribution.

In the regular model of \cite[Figure 7]{EdixhovenParent2022}, the Igusa component $A_0$ has multiplicity $20$, and at supersingular $s$ a component $D_s$ joins $A_0,E_s,F_s$. The three multiplicities are $(14,7,1)$ at $s=0$ and $(42,21,1)$ otherwise. Only the $F_s$ remain on the minimal model. For the pullback of $F_j$, the coefficients $a_j,x_{s,j},y_{s,j}$ at $A_0,D_s,E_s$ satisfy
\[
 y_{s,j}=x_{s,j}/2,\quad x_{0,j}=2(a_j+\delta_{0j})/3,\quad
 x_{s,j}=2(a_j+\delta_{sj})\ (s\ne0),\quad -7a_j+\sum_s x_{s,j}=0 .
\]
These equations give $(a_j)_j=(2,6,6,6)$. They follow by intersecting with the contracted components and using that the divisor of $41$ has zero intersection with every component. In particular $F_s^2$ before contraction is $-14$ or $-42$ according as $s=0$ or $s\ne0$. Intersecting with $F_s$ after the total pullback yields
\begin{equation}\label{eq:I41}
 I=\begin{pmatrix}
 -12&4&4&4\\4&-28&12&12\\4&12&-28&12\\4&12&12&-28
 \end{pmatrix}.
\end{equation}

The inert central CM points are unramified sections of $F_s$ at their supersingular reductions. The split outer points reduce at the ordinary locus of $A_0$; their total horizontal degree there is $20,40,40$ for $n=2,8,10$ respectively. An orbit of degree $e$ there intersects $A_0$ with length $e/20$. The inert outer points specialize on $E_s$ by \cite[Propositions 5.2.1 and 5.2.5]{HLLMP2026}. The nonsplit inertia torus acts transitively on the $21$ outer choices with stabilizer of order two modulo scalars, or on seven coarse choices at $D=-3$. Their degrees match the multiplicities of $E_s$ in the rows used here, yielding intersection length one for each orbit. The two $C_3$ orbits specialize to $E_0,E_3$, and the two $C_6$ orbits to $E_{28},E_{32}$. Combining these lengths with $a_j,y_{s,j}$ and the Hilbert-class-polynomial reductions of the central points gives the table.

\subsection{Horizontal cancellation at the bad prime}
On the noncuspidal smooth open of the minimal model, add a cyclic kernel of degree $n$ prime to $41$. The moduli description of \cite[Proposition 2.20]{LSV2026} gives a regular coarse model for these data and the two finite flat projections $\pi_1,\pi_2$. Finiteness follows by first adding a fine level prime to $41n$, adding the finite \'etale kernel there, and taking invariants of the finite algebra over the target. Flatness follows from regularity of source and target of the same dimension. The second projection uses the dual kernel. A rational section meets this open: on the regular model all branches of multiplicity greater than one and their nodes with $F_s$ have intersection with the total fiber greater than one. The surviving smooth points have supersingular $j$ and are noncuspidal.

The special fiber on this open has no diagonal component for the degrees used here. At equal source and target supersingular $j$, identify the two elliptic curves. An endomorphism $\alpha$ of norm $n$ with $a=\operatorname{Lie}(\alpha)$ acts on the affine Cartan parameter with linear coefficient $a/a^{41}$, by the conjugation formula of \cite[\S2]{LSV2026}. If the coarse map agreed identically with the identity, its two lifts would differ by a fixed geometric automorphism, since there are finitely many and the affine parameter line is irreducible. Compose $\alpha$ with that automorphism's inverse. The multiplier would then be $1$, making $\Trd(\alpha)^2-4n\equiv0\pmod{41}$. This negative discriminant has absolute value at most $4n<41$ in the rows under consideration. For the corresponding general diagonal argument see \cite[Proposition 5.3.9]{HLLMP2026}.

In the completion at the reduction of a section $y$, let $u$ be a relative parameter. In the summands with the same second reduction, the inverse diagonal has equation $\pi_2^*u-\pi_1^*u$. Its norm along $\pi_1$ cuts out the closure of $\Fix C_n$ because the inverse diagonal has no special-fiber component. Formation of this norm commutes with evaluation at $y$. Its value then has valuation $i_h(y,C_n(y))$, so $i_h(y,\Fix C_n)=i_h(y,C_n(y))$. Symmetry gives $i_h(y,C_n(z))=i_h(z,C_n(y))$. Therefore the entire horizontal part of
\[
 i_{41}\bigl(z-y,\Fix Z-Z(y)-Z(z)\bigr)
\]
cancels for each of the signed correspondences $Z$ we use. All the pairwise intersections have disjoint generic supports in the application: $y$ avoids the relevant self-loops and $z$ is a prospective non-CM point. At good primes $v\ne q$ the same cancellation is the diagonal calculation of \cite[Lemma 3.1]{Jaswal121}.

If $y$ and $z$ reduce to components $i$ and $j$ at $41$, respectively, write $Iv=e_i-e_j$. The surviving local intersection is
\begin{equation}\label{eq:vertical41}
 w_Z=v^{\mathsf t}\bigl(\md(\Fix Z)-B_Z(e_i+e_j)\bigr).
\end{equation}
Here $B_Z$ counts cyclic kernels from the component indexing its column to the component indexing its row. For finite flat maps on the smooth open, these counts give the generic ranks over the components and thus the fiber lengths at special coarse points as well. The formula is independent of a constant added to $v$ because $\Tr Z=0$ gives total degree zero. It gives the full local height contribution $-w_Z\log_q 41$.

\section{Uniqueness in the eight level-\texorpdfstring{$41$}{41} residue discs}\label{sec:local83}

Use the notation of Section~\ref{sec:bad_lattice}. We prove local uniqueness by comparing two first-order congruences on each of the eight discs isolated by Proposition~\ref{prop:global41}.

\subsection{Correspondences and local parameters}
The default correspondences are $Z_1=5C_2-4C_8$ and $Z_2=3C_2-4C_{10}$. At $D=-28$ we use $Z_2$ and $Z_c=C_3+C_6-3C_2$. At $D=-7$ we use $Z_a=C_6-C_3$ and $Z_b=C_3-2C_{10}$. These correspondences are symmetric and the trace table gives trace zero for each of them.

We verify that none of the constituent cyclic correspondences passes through the reduction of $(y_D,y_D)$ at $q$. The following bound lets us do the test even when there are self-loops on the underlying $j$-line. Let $p$ be the level, suppose $q>4$, $(pq,nD)=1$, $4n<p^2$, and $n|D|<p^2$. A self-loop would give a degree-$n$ endomorphism $\alpha$ of the reduced elliptic curve whose action on $p$-torsion normalizes the CM Cartan. Put $\gamma=\sqrt D$ in the specialized CM order. If $\alpha$ centralizes the Cartan on the torsion, the commutator is $[p]\eta$. Its derivative vanishes because derivatives of elliptic endomorphisms commute, hence any nonzero $\eta$ is inseparable of degree at least $q$. But the triangle inequality for the square root of the reduced norm gives $\deg[\alpha,\gamma]\le4n|D|<qp^2$. Thus $\alpha$ commutes with $\gamma$. In the outer coset $\Trd(\alpha)\equiv0\bmod p$, so the trace bound gives $\Trd(\alpha)=0$. The anticommutator with $\gamma=2\omega_D-\delta$ is the scalar $2\Trd(\alpha\omega_D)$, even, divisible by $p$, and of absolute value at most $2\sqrt{n|D|}<2p$. It is zero, which contradicts separability of both factors by taking derivatives. In the centralizing case $\alpha$ must belong to the CM field, and then to the original order. Indeed its multiple by the conductor lies in that order; killing the conductor torsion in the special fiber is equivalent to killing it in the generic fiber, since the conductor is prime to $q$. Division by that conductor in the original endomorphism ring proves the assertion. An allowed self-loop must therefore come from a primitive norm-$n$ element of the original order.

For the six default discs, $2$ is inert in the CM field, and the three degrees $2,8,10$ have odd $2$-adic valuation. For $D=-7$ the degrees $3,6,10$ each have an inert prime of odd valuation. For $D=-28$, this also handles $3,6,10$, and the order at conductor $2$ has no solution of $a^2+7b^2=2$. This verifies the no-self-loop condition in all eight discs. The certificate additionally checks the Cartan-level loops by isogeny enumeration at the three supersingular targets $D=-11,-12,-27$.

For each center, $j-j(y_D)$ is an integral parameter. Away from $j=0,1728$ this follows from the moduli description since $q$ is prime to the level. The only exceptional reduction in our list is $y_{-3}$. Its cubic automorphisms fix its Cartan, and in the deformation model $Y^2=X^3+A X+1$ they act on $A$ by cube roots of unity. The coarse parameter is $A^3$, and the ratio $j/A^3$ at zero is $256$, a unit. In this model the weight-two forms have terms of degrees $2,5,\ldots$ in $A$. If $F$ is the form giving $\omega$, we use $\omega/dj=-\Delta F/(E_4^2 E_6)$ with $E_4=-48A$, $E_6=864$, and $\Delta=-16(4A^3+27)$. This gives $\omega/dj$ at zero from the coefficient of $A^2$ in $F$ divided by $4608$. An independent Ramanujan expansion checks the two coefficients used in the calculation.

\subsection{Congruences on a single disc}
Take $y=y_D$ and suppose $z\ne y$ is rational and has the same reduction. We may take $z$ non-CM, by the known integral-$j$ classification \cite{BBM2013} and the distinct complete reductions of its points. Set $P=[z-y]$, $\tau=j(z)-j(y)$, $t=\tau/q\bmod q$, and $D_Z=\Fix Z-2Z(y)$ for one of the chosen correspondences. Trace zero gives $\deg D_Z=0$. Write
\begin{align*}
 E_y(\omega)&=(\omega/dj)(\bar y),&
 \nu_Z&=\overline{(\omega_{D_Z}/dj)(y)},\\
 H_Z&=\bar\beta(E_y,\overline{\kappa[D_Z]}),&
 Q_Z&=\bar\beta(E_y,ZE_y),\qquad L_Z=\nu_Z-H_Z.
\end{align*}
Here $\omega_{D_Z}$ is the normalized differential of the third kind. The height identity with the bad correction, proved by the cancellations in Section~\ref{sec:bad_lattice}, is
\begin{equation}\label{eq:local-identity83}
 \int_y^z\omega_{D_Z-Z(z-y)}
      = h(P,[D_Z])-h(P,ZP)+w_Z\log_q 41 .
\end{equation}
This is the identity of \cite[\S3]{Jaswal121} with the additional bad term. Since there is no constituent self-loop on this disc, all divisors in the integral have support outside it. The difference $Z(z-y)$ has degree zero in every residue disc, so its third-kind differential on the target disc is $q$-divisible by \cite[Proposition 2.6(a) and Lemma 2.8]{Jaswal121}. The remaining differential has integral coefficients. Integrate in the parameter $j-j(y)$: the coefficients from degrees $m\ge1$ after division by $\tau\ne0$ contain $\tau^m/(m+1)\in q\Z_q$. It follows that the left side divided by $\tau$ reduces to $\nu_Z$. The analogous integration of regular differentials gives $\tau^{-1}\log P\equiv E_y\pmod q$, integrally. Using Proposition~\ref{prop:saturated83}, if $w_Z=0$ we may divide \eqref{eq:local-identity83} by $\tau$ and conclude
\begin{equation}\label{eq:lin83}
 L_Z+tQ_Z=0.
\end{equation}
In particular this condition applies also to a deeper point with $t=0$. For any of the possible $w_Z$ we may divide the exact identity by $q$ instead; since $\log_q(41)/q=-36\bmod q$, this gives
\begin{equation}\label{eq:quad83}
 t(L_Z+tQ_Z)+36w_Z=0 .
\end{equation}

\subsection{The finite-field certificate}
The evaluations of $\nu_Z,H_Z,Q_Z$, in correspondence order, are as follows. The method and reproducible inputs are specified in Appendix~\ref{app:certificate}.
\begin{center}
\begin{tabular}{@{}rcllll@{}}
\toprule
$D$&$Z$&$(\nu_Z)$&$(H_Z)$&$(Q_Z)$&Roots of \eqref{eq:lin83}\\
\midrule
$-3$  & $Z_1,Z_2$ & $(74,63)$ & $(57,3)$ & $(81,21)$ & $50,\ 9$\\
$-11$ & $Z_1,Z_2$ & $(28,10)$ & $(81,19)$ & $(64,78)$ & $54,\ 48$\\
$-12$ & $Z_1,Z_2$ & $(4,45)$  & $(52,3)$ & $(62,50)$ & $57,\ 39$\\
$-19$ & $Z_1,Z_2$ & $(18,56)$ & $(13,5)$ & $(53,57)$ & $14,\ 69$\\
$-27$ & $Z_1,Z_2$ & $(9,3)$   & $(65,60)$& $(81,40)$ & $55,\ 45$\\
$-28$ & $Z_2,Z_c$ & $(64,78)$ & $(20,63)$& $(19,43)$ & $37,\ 73$\\
$-67$ & $Z_1,Z_2$ & $(77,55)$ & $(34,66)$& $(46,71)$ & $55,\ 6$\\
\bottomrule
\end{tabular}
\end{center}
For clarity, the matrices in \eqref{eq:vertical41} can be reproduced from
\[
 B_{C_2}=\begin{pmatrix}0&1&0&0\\3&0&0&2\\0&0&2&1\\0&2&1&0\end{pmatrix},\quad
 B_{C_3}=\begin{pmatrix}1&0&1&0\\0&1&2&1\\3&2&0&1\\0&1&1&2\end{pmatrix},\quad
 B_{C_5}=\begin{pmatrix}0&0&1&1\\0&2&3&1\\3&3&0&2\\3&1&2&2\end{pmatrix}.
\]
Use $B_{C_6}=B_{C_2}B_{C_3}$, $B_{C_8}=B_{C_2}^3-5B_{C_2}$, $B_{C_{10}}=B_{C_2}B_{C_5}$. Equation~\eqref{eq:vertical41} gives $w_Z=0$ for every row of the table for every component of $z$. The distinct two roots exclude $z$ in each of those seven discs.

At $D=-7$ the pairs of values for $Z_a,Z_b$ are $(\nu_a,\nu_b)=(47,4)$, $(H_a,H_b)=(50,31)$, $(Q_a,Q_b)=(54,15)$, and $(L_a,L_b)=(80,56)$. For $j(z)\bmod41$ equal to $0$ or $3$, equation~\eqref{eq:vertical41} gives $(w_a,w_b)=(-1/20,1/40)$. For $28$ or $32$ both values are zero. Thus $Z_a+2Z_b$ has zero bad term on every component and \eqref{eq:lin83} for that combination gives $26+t=0$, so $t=57$. Substitution in the two instances of \eqref{eq:quad83} gives $(27,28)$ in the first two components and $(62,52)$ in the other two. This excludes a second point in the last disc and, together with Proposition~\ref{prop:global41}, proves Theorem~\ref{thm:main41}.

\section{Localization and arithmetic at level \texorpdfstring{$43$}{43}}\label{sec:level43}

\subsection{Joining local data with a singular Fourier coordinate}
Set $p=43$, $m=3$, and $y_0=y_{-67}$ in Section~\ref{sec:descent}. For $k=2,4,\ldots,18$ the Tate-order sum from \eqref{eq:tate_order} is zero modulo $43$ after weighting by $n^k$ on the norm shells. Galois covariance gives the same divisibility at all cusps. Proposition~\ref{prop:kummer_nonintegral} thus applies to every rational point at this level. The multipliers from Lemma~\ref{lem:global_label} are
\[
 \begin{split}
  (H_{173}(k))_k&=(35,33,8,10,35,13,37,0,23),\\
  (H_{431}(k))_k&=(33,5,10,40,25,10,17,36,40),
 \end{split}
\]
using roots of unity $6$ and $2$ respectively. The coordinate $k=16$ gives a necessary zero condition on the base-point-subtracted local values at $173$. The coordinate of the global label at $16$ can be recovered at $431$.

The finite-field procedure of Section~\ref{subsec:sieve41} gives $278$ and $677$ complete coarse points at the two primes, including $21$ cusps in each. At both primes the raw nine-coordinate tuples are distinct, which is checked against the independent point counts. At $173$ the zero condition leaves eleven rows. Normalize their eight remaining coordinates by the nonzero $H_{173}(k)$, and join with the projection to those coordinates of the regular $431$ table. Four pairs remain, as shown here:
\begin{center}
\begin{tabular}{@{}rrrl@{}}
\toprule
$D$&$j\bmod173$&$j\bmod431$&$\phi(y_D)$\\
\midrule
$-4$ & $171$ & $4$ & $(40,20,0,0,11,38,1,30,26)$\\
$-11$ & $102$ & $419$ & $(19,22,29,22,27,25,3,33,5)$\\
$-16$ & $143$ & $19$ & $(7,36,4,1,35,38,1,34,8)$\\
$-67$ & $22$ & $101$ & $(0,0,0,0,0,0,0,0,0)$\\
\bottomrule
\end{tabular}
\end{center}
The class-number-one inert CM orders give rational points and their reductions at $431$ have distinct $j$-values. Thus their pairs account for the entire table. One can also identify their Cartan structures at these primes by computing the mod-$43$ action of a CM generator with a small cyclic kernel. We check these structures again at $947$, where the four labels are reproduced and differ from all cusp labels there. This proves Theorem~\ref{thm:main43}(a).

\subsection{Rank and intersection data}
The Fricke-plus newspace at level $43^2$ has the exact orbit decomposition of Theorem~\ref{thm:main43}(b). Use \eqref{eq:central-derivative} with $p=43$ and $160$ coefficients per constituent. The tail is less than $7.590\cdot10^{-11}$. At $128$ and $224$ bits the rigorous intervals for all $60$ central derivatives lie above $0.69158$. The Chen isogeny and the same rank-one theorem used at level $41$ give the claimed rank. The twisted modular symbols for $D=-4,-67$ have nonzero central values on sets of orbits of total dimensions $59,57$ with union the full newspace; these tests are over the exact coefficient fields.

For the bad fiber, work after unramified base change and order the surviving components by the supersingular values $8,41$ and the two roots of $x^2+19x+16$ over $\F_{43^2}$. Put $e=(2,1,1,1)$, the elliptic automorphism orders modulo signs, and $s=(1/2,1,1,1)^{\mathsf t}$. Applying \cite[Theorem 3.8]{EdixhovenParent2022}, after contracting the Drinfeld branch at $1728$ the survivor there meets the Igusa component $A_0$ directly. The other three survivors meet $A_0$ through Drinfeld components of multiplicity $44$, each with an extra tail of multiplicity $22$. The ordinary $j=0$ tail consists of components of multiplicities $14,7$. The multiplicity of $A_0$ is $21$, and the total fiber relation gives $A_0^2=-7$. If $\alpha_j$ is the coefficient of $A_0$ in the pullback of the survivor $F_j$, the coefficients of the corresponding ordinary-$j=0$ tail are $2\alpha_j/3,\alpha_j/3$, and those of a supersingular Drinfeld component and its tail are $2(\alpha_j+\delta_{ij}),\alpha_j+\delta_{ij}$. Imposing zero intersection with $A_0$ gives $\alpha_{1728}=3$ and $\alpha_j=6$ otherwise. The intersections of the surviving components are therefore
\[
 I_{43}=12ss^{\mathsf t}-42\operatorname{diag}(s).
\]
The fixed-divisor calculations, using the norm and specialization procedure of Section~\ref{subsec:41models}, give the following inputs. The degree of the ordinary contribution is $21,42,42$ in the three rows, and it meets the Igusa component of multiplicity $21$.
\begin{center}
\begin{tabular}{@{}rrll@{}}
\toprule
$n$&$\Tr(C_n)$&$\md(\Fix C_n)$&$\operatorname{diag}(B_{C_n})$\\
\midrule
$2$&$-8$&$(4,6,6,6)$&$(1,0,0,0)$\\
$7$&$-15$&$(6,12,14,14)$&$(0,0,2,2)$\\
$8$&$-16$&$(6,18,16,16)$&$(0,6,4,4)$\\
\bottomrule
\end{tabular}
\end{center}
Here the operators $B$ count from column to row. For a trace-zero combination, the vertical correction is obtained from \eqref{eq:vertical41} with $I_{43}$ in place of $I$. With $\varepsilon_i$ the standard column at $i$, solve $I_{43}v=\varepsilon_i-\varepsilon_j$ by $v=(e_j\varepsilon_j-e_i\varepsilon_i)/42$. Dual isogenies give $e_i B_{ij}=e_j B_{ji}$, which cancels the cross terms. Thus
\[
 w_Z(i,j)=\Phi_Z(j)-\Phi_Z(i),\qquad
 \Phi_Z(i)=e_i\bigl(\md(\Fix Z)_i-(B_Z)_{ii}\bigr)/42 .
\]
The table gives constant $\Phi_Z$ for both $2C_2-C_8$ and $15C_2-8C_7$. At the ordinary reduction of $y_{-67}$ at $173$ the CM endomorphism ring remains the order of discriminant $-67$. The degrees $2,8$ are excluded by inertness of $2$, and the norm equation $(a^2+67 b^2)/4=7$ in the maximal order has no solution. This proves the bad vertical and self-loop assertions of Theorem~\ref{thm:main43}(c).

\subsection{A conditional denominator bound}
Let $\phi(y_D)$ be one of the four relative labels, and let $b_k$ be the absolute Fourier coefficient of $[W_{e^{(k)}}(y_0)]$ at $k$. The $b_k$ are recovered at $431$ because all multipliers are nonzero. A prime $q\equiv1\bmod43$ in a denominator forces reduction to a cusp $c_d$. The necessary condition from \eqref{eq:split_cusp_symbol} is
\begin{equation}\label{eq:denom43}
 H_q(2k)\,(m^{-2k}-m^2)(-3)^k d^{-k}
   =H_q(k)(b_k+\phi_k(y_D)) \qquad(k=2,4,\ldots,18)
\end{equation}
for some $d$ and $D$ from the table. Exact evaluation gives no solution for the $15{,}807$ primes $q\equiv1\bmod43$ up to $10^7$. Each such denominator prime has exponent at least $43$ by Proposition~\ref{prop:kummer_nonintegral}'s Tate inertia argument.

To compute the relative density of the compatibility condition itself, put $K=\Q(\zeta_{43})$. The classes of $\eta_b$ remain independent in $K^\times/K^{\times43}$ by Lemma~\ref{lem:global_label} and restriction followed by the norm for the degree-$2$ extension $K/F$. The Kummer extension of $K$ adjoining their $43$rd roots has degree $43^{21}$, and Chebotarev gives uniform distribution of the power-residue vector at the primes of $K$ over split rational primes. Changing the prime above a split rational prime permutes the cusp indices and makes the corresponding Galois change of variables in \eqref{eq:denom43}; the union condition is invariant. After the invertible Fourier transform, the active coordinates of $H_q(k)$ are on the directed paths with vertex sequences
\[
 (1,2,4,8,16),\quad(3,6,12),\quad(5,10),\quad(7,14),\quad(9,18),
\]
where index $i$ denotes the coordinate $H_q(2i)$. For each of the $4\cdot21$ label-cusp choices, the root value determines all values on each path by \eqref{eq:denom43}. If the root is zero, its whole path is zero. For a prescribed subset $S$ of roots with nonzero value, count the distinct projected ratio patterns $n_S$. The number of admissible active vectors is $\sum_S n_S\,42^{|S|}$. The inactive coordinates are unrestricted. The computation yields
\[
 \frac{\sum_S n_S42^{|S|}}{43^{14}}
 =\frac{12347408011}{73885357344138503765449},
\]
which is the density asserted in Proposition~\ref{prop:denom43}. In particular the bound concerns possible denominator primes in the split congruence class, without assuming either integrality or local uniqueness on $X_{43}$.

\appendix
\section{Evaluation and computational certificates}\label{app:certificate}

\subsection{Reduction of the differential of the third kind}
Let $D$ be a degree-zero rational divisor and write $\bar D$ for its reduction on the good special fiber over $\F_q$. Put $N=\#J(\F_q)$. Over the special fiber there is a function $f$ with $\operatorname{div}f=N\bar D$, and $N^{-1}df/f$ is Cartier-fixed. It is the unique Cartier-fixed differential with these residues, as $1-C$ on regular differentials is invertible. It gives the reduction of the normalized third-kind differential on every disc off $\bar D$: lift $f$ with its polar and zero divisors supported above $\bar D$ as in \cite[Lemma 2.8]{Jaswal121}. The difference from this lift's logarithmic differential has degree zero on every disc and reduces to zero away from the support by \cite[Proposition 2.6]{Jaswal121}.

We compute the value of this reduced differential $\nu$ without constructing $f$. In a parameter $u$ at a target $P$, construct a function $g$ with principal part $1/u+h_P^q-h_P$ at $P$, with principal parts of the form $h_R^q-h_R$ at all its other poles, and regular at the support of $\bar D$. Cartier invariance gives $\operatorname{res}(h_R^q\nu)=\operatorname{res}(h_R\nu)^q$, including traces to $\F_q$ at nonrational points. The residue theorem yields
\[
 (\nu/du)(P)=-\sum_R \operatorname{ord}_R(\bar D)
                  \operatorname{Tr}_{k(R)/\F_q} g(R).
\]
For the explicit construction put $M=K_X+\mathrm{Cusps}$ of degree $126$, and choose a basepoint-free pencil $s,t\in H^0(M)$ with $s(P)=0$, $t(P)\ne0$ and neither vanishing on $\bar D$. We test basepoint-freeness by verifying surjectivity of the pencil multiplication $sH^0(2M)+tH^0(2M)\to H^0(3M)$. The coordinate $u=s/t$ makes $R=\mathcal O(X\setminus\{t=0\})$ free of rank $126$ over $\F_q[u]$. Choose the basis by degrees in the graded module for the pencil. The degrees are $0$ once, $1$ seventy-one times, and $2$ fifty-four times, by Riemann--Roch and the pencil exact sequence. The $u=0$ fiber is tested to be reduced using a multiplication matrix with squarefree characteristic polynomial; its idempotent at $P$ is denoted $e_P$.

In $R/(u^q)$ solve for $w\in R/uR$ by requiring that
\[
 G\equiv w^q-u^{q-1}w+u^{q-1}e_P\pmod{u^q}
\]
have a representative $G=F/t^q$ for $F\in H^0(qM)$. The only forbidden coefficients are in degree $q-1$ on the fifty-four basis vectors of degree $2$. They give a linear system of rank $54$ in each computation. Any solution gives $g=G/u^q$ with the required principal parts. The formula is unchanged by the choice of lifts of $e_P,w$ into $R/(u^q)$. Two pencils with distinct seeds, including an exact modular matrix implementation, are used for each $\nu_Z$. The rational-function values are traced at the full Cartan points of each divisor and normalized by $du/dj$ at the target.

\subsection{Divisors and global logarithms}
Write $H_D$ for the Heegner divisor at CM discriminant $D$, with $y_D=H_D$ at class number one, and $O_D$ for the fixed points obtained from the outer Cartan choices for a trace-zero element. The norm count underlying Section~\ref{subsec:41models} gives
\begin{align*}
 F_2=\Fix C_2&=2y_{-7}+O_{-8},\\
 F_3&=2y_{-11}+y_{-12}+y_{-3}+O_{-12}+O_{-3},\\
 F_6&=2H_{-15}+H_{-24}+O_{-24},\\
 F_8&=(T_2-1)F_2,\\
 F_{10}&=2H_{-15}+2H_{-24}+O_{-40}.
\end{align*}
For $F_8$, the conductor-raising $2$-isogenies from $O_{-8}$ give $O_{-32}$ and the unique horizontal isogeny fixes the original Cartan. The relation for the $y_{-7}$ part follows from the two horizontal $2$-isogenies and the conductor-raising one. The images $C_n(y_D)$ are found from the cyclic kernels, using the same modular polynomials and tracking the transported level structure. At $D=-3$, for example, these are $3y_{-12}$, $3H_{-192}$ and $3H_{-300}$ for $n=2,8,10$.

For global logarithms of these divisors, first apply the unit $B_q$ and compute by small Coleman integrals, then invert $B_q$ in the Hecke algebra. For a target parameter $s=j-j_0$, use the classical Hecke polynomial
\[
 \Phi_q(j'_0,j_0+s)=s^{q+1}+\sum_{m=1}^{q+1}a_m s^{q+1-m},
\]
where the source $j'_0$ is the CM lift indexing the matching Frobenius source. The reductions at supersingular sources put the $q+1$ roots in the corresponding residue disc. At the ordinary sources of class number one both canonical CM targets have the same lifted $j$, and for the ordinary class-number-two sources here both norm-$q$ prime ideals represent the nontrivial class. Thus the canonical targets have $s=0$ after matching the source with the conjugate CM point. At the outer Cartan sources apply the same matching to each Frobenius orbit; the computations check the transported Cartan structure before assigning the weights. The $a_m$ are in $q\Z_q$ (or its unramified extension). Newton's identity gives
\[
 -\frac{1}{m}\sum_\ell s_\ell^m
  =[U^m]\log\left(1+\sum_{d=1}^{q+1}a_d U^d\right)
  \equiv a_m \pmod{q^2},
\]
with $a_m=0$ for $m>q+1$. The congruence follows coefficientwise since $n-v_q(n)\ge2$ for $n\ge2$. Consequently the contribution to $\kappa[B_q D]$ is computed with weights $a_m/q$ on $[s^{m-1}](\omega/dj)$, followed by the sum over the matched fibers. The jet coefficients are calculated by lifting the $41$-torsion with Hensel's lemma, and the coefficient at $m=q$ is independently checked by Cartier. The complete $y_{-19}$ vector agrees with the Serre--Tate construction of Proposition~\ref{prop:saturated83}. At $y_{-3}$ use the two relations
\[
 T_2y_{-3}=3y_{-12},\qquad (T_3-1)y_{-3}=3y_{-27}.
\]
They give the same normalized degree-zero logarithm after applying $B_q$, since both operators are invertible at $83$. The resulting logarithms and tangents give $H_Z,Q_Z$ by \eqref{eq:height-pairing83}.

\subsection{Files and replay}
The ancillary directory supplies arithmetic inputs, finite-field tables, source programs, and output certificates. Run
\[
 \texttt{python -B -X utf8 anc/ancillary-replay.py}.
\]
This verifies the manifest and replays the rank, cusp, CM-structure, and final disc checks. Passing \path{--full-enumeration} also recomputes the four complete finite-field tables. The eight-disc checker uses the supplied height and differential certificates. The separate programs below reconstruct these inputs.

\begin{itemize}
\item The global label computations are in \path{level41_agent/sieve41.py} and \path{level43_agent/sieve43.py}. Use \path{round5/tate_cusps41.py} for a separate direct Tate expansion at level $41$. The audit at $947$ is \path{level43_agent/audit_cm43.py}, and the denominator and density code is \path{level43_agent/density43.py}.
\item The rank scripts \path{formal_immersion_calc/hec41.gp} and \path{level43_audit/hec43.gp} produce exact coefficients and isolating data for the embeddings. The matching \path{certify_hec41.py} and \path{certify_hec43.py} propagate Arb balls with rigorous tail bounds. The two twisted evaluations at level $43$ use \path{level43_audit/heegner43.gp}.
\item The saturation and global height inputs are under \path{round2/valuation/}. The scripts \path{two_separators41.gp}, \path{cm_jets41.py}, and \path{hecke_span41.gp} compute the integral Hecke blocks, the jets, and the spanning data. The mixed intersections are computed by \path{cm_height41.py}. The fixed-divisor and component data use \path{round3/bad41/norms_and_traces.gp}, \path{round3/bad41/component_matrices.gp}, and \path{level43_agent/bad_vertical43.gp}.
\item The local Artin--Schreier computations are under \path{round4/} and \path{round5/}. The pencil code is \path{round4/pencil83.py}; the output packets store the seed, arithmetic engine, normalization, and residue values. The Newton-log and tangent calculations are in \path{round4/height/cm_log83.py}, \path{round5/height/cm_targets83.py} and the supplementary scripts for the special targets. The program \path{round5/classify41.py} checks the two finite-field values per target against the archived height values, solves the vertical systems over $\Q$, and verifies all the local obstructions.
\end{itemize}

The computations use PARI/GP 2.15.5, Python, and \texttt{python-flint} 0.9. The programs that sample torsion bases or pencils verify the required algebraic conditions on the resulting objects. Rank positivity is obtained by interval arithmetic, and the height obstructions are exact congruences over $\F_{83}$. See \path{anc/ancillary-README.log} for commands and the distinction between checking the saved certificates and regenerating their inputs.

\end{document}